\documentclass[11pt,reqno,oneside]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[letterpaper,textwidth=6.04in,textheight=8.86in,centering,
            headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{mathtools}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,decorations.markings}
\definecolor{link}{RGB}{19,66,103}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdfdisplaydoctitle=true,bookmarksnumbered=true,
  pdftitle={A polynomial inverse theorem for the three directions in Green's Problem 55},
  pdfsubject={Additive combinatorics and directional Gowers norms}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F_p}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathop{\mathbb E}\nolimits}
\newcommand{\ep}{e_p}
\newcommand{\one}{\mathbf 1}
\newcommand{\bx}{\square}
\newcommand{\Rnorm}{\mathcal R}
\newcommand{\T}{\mathcal T}
\newcommand{\ph}{\varphi}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sH}{\mathcal H}
\newcommand{\sK}{\mathcal K}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\vect}{vec}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\app}[1]{Appendix~\ref{#1}}
\allowdisplaybreaks[1]
\makeatletter
\def\@settitle{\begin{center}\fontsize{16}{19}\selectfont\bfseries\@title\par\end{center}}
\def\ps@paper{\let\@mkboth\@gobbletwo
  \def\@oddhead{\small\hfil\textsc{A polynomial inverse theorem for three directions}\hfil\llap{\thepage}}
  \let\@evenhead\@oddhead\def\@oddfoot{}\let\@evenfoot\@oddfoot}
\def\ps@firstpage{\ps@empty\def\@oddfoot{\small\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\title[A polynomial inverse theorem for three directions]{A polynomial inverse theorem for the\\three directions in Green's Problem 55}

\begin{document}
\begin{abstract}
Let $G=\F^n$, where $p$ is an odd prime. Suppose that a function $f\colon G^2\to\C$ of modulus at most one has cube average at least $\delta$ in the horizontal, vertical and antidiagonal directions. We prove that $f$ has correlation at least $\delta^{Cp^3}$ with a phase of the form $a(x)b(y)c(x+y)\ep(B(x,y))$, where $B$ is bilinear and $C$ is absolute. This gives a polynomial bound in Wrigley's inverse theorem for each fixed $p$. The proof gives a lower bound for tensor powers of $f$ in which the factor depending on $|G|$ is independent of the number of copies. To return to $f$, we use permutation symmetry to control bilinear terms between copies and a tensor inequality of Nilsson to control the three remaining factors.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $p$ be an odd prime and let $G=\F^n$. We call a complex-valued function \emph{one-bounded} if its modulus is at most one, and a \emph{phase} if its modulus is identically one. Write $\Delta_h f(z)=f(z+h)\overline{f(z)}$. Our object of study is the cube average
\begin{equation}\label{eq:beta}
 \beta(f)=\E_{x,y,h,k,t\in G}
       \Delta_{(h,0)}\Delta_{(0,k)}\Delta_{(t,-t)} f(x,y).
\end{equation}
All averages are uniform, and the variables in an average are independent unless we specify a constraint. We shall see in \sect{sec:free} that $\beta(f)$ is real and nonnegative.

Which phases can we multiply $f$ by without changing \eqref{eq:beta}? Any phase in $x$ alone disappears upon taking the vertical difference. Similarly, the horizontal difference removes phases in $y$, and the antidiagonal difference removes phases in $x+y$. There is a fourth possibility. If $B\colon G\times G\to\F$ is bilinear and $\ep(s)=\exp(2\pi i s/p)$, then
\[
  \Delta_{(h,0)}\Delta_{(0,k)}\ep(B(x,y))=\ep(B(h,k)).
\]
The right-hand side is constant in $x,y$, so the third difference removes it.

Green's Problem~55 \cite{Green} asks for an inverse theorem for this configuration. We follow Wrigley \cite{Wrigley} in pairing the antidiagonal shift with a factor in $x+y$. Reflecting $y$ gives the convention with a diagonal shift and a factor in $x-y$. For the corresponding exact difference equation over the circle, see Austin \cite[Example~1.6]{Austin}.

\begin{theorem}\label{thm:main}
There is an absolute constant $C>0$ with the following property. Let $p$ be an odd prime, let $G=\F^n$, and suppose that $f\colon G^2\to\C$ is one-bounded. If $\beta(f)\ge\delta>0$, then there are phases $a,b,c\colon G\to\C$ and an alternating bilinear form $B\colon G\times G\to\F$ such that
\[
 \abs{\E_{x,y} f(x,y)\overline{a(x)b(y)c(x+y)\ep(B(x,y))}}
 \ \ge\ \delta^{Cp^3}.
\]
\end{theorem}

Wrigley \cite[Theorem~1.1]{Wrigley} obtained the lower bound $p^{-(C/\delta)^C}$. The improvement here is the polynomial dependence on $\delta$ for fixed $p$. The dependence of our exponent on $p$ comes entirely from the bounded-torsion Freiman--Ruzsa theorem of Gowers, Green, Manners and Tao \cite{GGMT}.

\subsection{The correlation and its tensor powers}\label{sub:power}
For a function $w$ on $V^2$, where $V$ is any finite-dimensional vector space over $\F$, put
\[
 \tau(w)=\max_{a,b,c,B}
 \abs{\E_{x,y\in V} w(x,y)\overline{a(x)b(y)c(x+y)\ep(B(x,y))}} .
\]
Here $a,b,c$ range over one-bounded functions on $V$ and $B$ ranges over all bilinear forms on $V$. Compactness gives a maximum. Optimizing each function in turn, pointwise and with the other factors fixed, shows that we may take all three to be phases. We may also take $B$ alternating. Indeed, its symmetric part $S$ satisfies
\begin{equation}\label{eq:symmetric}
 S(x,y)=Q(x+y)-Q(x)-Q(y),\qquad Q(x)=\tfrac12 S(x,x),
\end{equation}
so the three one-variable factors absorb $\ep(S)$.

Write $N=|G|$. For $X=(x_1,\ldots,x_r)$ and $Y=(y_1,\ldots,y_r)$ in $G^r$, define
\[
 f^{\otimes r}(X,Y)=\prod_{i=1}^r f(x_i,y_i),
 \qquad \eta_r=\tau(f^{\otimes r}).
\]
Our proof uses the tensor power trick. We will allow a factor that depends on $N$ in the lower bound for $\eta_r$. The point is to pay for this factor just once, however large $r$ may be.

\begin{proposition}[Lower bound]\label{prop:lower}
There is an absolute $C_0>0$ such that if $f$ is one-bounded and $\beta(f)\ge\delta>0$, then for every power of two $r\ge1$,
\begin{equation}\label{eq:lower}
  \eta_r\ge\left(\frac{\delta^{2048r}}{2N^2}\right)^{C_0p^3}.
\end{equation}
\end{proposition}

To use \eqref{eq:lower} we need to pass from a test for $f^{\otimes r}$ to a test for $f$. Taking products of tests gives $\eta_r\ge\tau(f)^r$, which goes in the wrong direction. A general test for $f^{\otimes r}$ may contain terms such as $\ep(B(x_1,y_2))$. Even if no such term occurs, the function $a(X)$ may depend jointly on all $r$ coordinates. We will deal with these two difficulties separately.

\begin{proposition}[Upper bound]\label{prop:upper}
For every one-bounded $f$ and every integer $r\ge1$,
\begin{equation}\label{eq:upper}
  \eta_r\le D_r^{3/25}\tau(f)^{r/200},
  \qquad D_r=\binom{r+N^2-1}{N^2-1}.
\end{equation}
\end{proposition}

\begin{proof}[Proof of \thm{thm:main} assuming Propositions~\ref{prop:lower} and~\ref{prop:upper}]
Keep $G$ fixed and take $r$-th roots in \eqref{eq:lower} and \eqref{eq:upper}. Since $D_r$ is a polynomial in $r$ for fixed $N$, we obtain, as $r$ tends to infinity through powers of two,
\[
 \delta^{2048 C_0p^3}\le \tau(f)^{1/200}.
\]
This proves the theorem with $C=409600 C_0$.
\end{proof}

\subsection{Outline of the proof}
For the lower bound, first replace $(t,-t)$ in \eqref{eq:beta} by a uniform element of $G^2$. Averaging over the unrestricted shift gives a squared modulus. Fourier analysis and polynomial Freiman--Ruzsa then yield a bilinear phase with factors in $x$ and $y$ alone (\sect{sec:free}). The question is how to obtain such an unrestricted shift from the three shifts we have.

Write a point as a triple $(x,y,z)$ with $x+y+z=0$. Each of the original shifts transfers an element of $G$ between two of the three coordinates. We represent these transfers by the edges of a triangle. A Cauchy--Schwarz argument lets us double the number of copies of $f$ while keeping the transfers on a single cycle (\sect{sec:cycle}). The resulting shifts are uniform subject to one sum constraint. By arranging the doublings carefully, we confine this constraint to two extra coordinates. Fixing them gives the cost $N^{-2}$ in \eqref{eq:lower} (\sect{sec:lower}).

For the upper bound we exploit the invariance of $f^{\otimes r}$ under permutations of the pairs $(x_i,y_i)$. This limits the rank of the bilinear terms between any two disjoint groups of copies. A matrix completion argument then allows us to remove all such terms at once (\sect{sec:rank}). To handle the remaining factors we use a theorem of Nilsson \cite{Nilsson} on positive operators (\sect{sec:upper}). We give a proof of the required tensor inequality in \app{app:tensor}.

\subsection{Conventions}
For functions we use normalized $L^q$ norms and the inner product $\ip{u}{v}=\E u\overline v$. We write $V^*$ for the linear dual of $V$ and $\chi_\xi(y)=\ep(\xi(y))$ for $\xi\in V^*$. All ranks of bilinear forms are over $\F$. Traces of operators are unnormalized. We will explicitly indicate when we use Euclidean spaces with counting measure.

\section{An inverse theorem with an unrestricted shift}\label{sec:free}

For a function $d\colon V^2\to\C$ define its box norm by
\begin{align}
 \|d\|_\bx^4
 &=\E_{x,x',y,y'} d(x,y)\overline{d(x',y)d(x,y')}d(x',y')
       \notag\\
 &=\E_{x,x'}\abs{\E_y d(x,y)\overline{d(x',y)}}^2. \label{eq:rectangle}
\end{align}
Changing variables from $x',y'$ to $x+h,y+k$ shows that
\[
 \beta(w)=\E_t\|\Delta_{(t,-t)}w\|_\bx^4.
\]
This proves the nonnegativity of $\beta$. We shall compare it with the average
\[
 \Rnorm(w)^8=\E_{u,v}\|\Delta_{(u,v)}w\|_\bx^4.
\]
The two coordinates of the last shift are now independent. This allows us to average out a whole copy of the rectangle.

\begin{proposition}\label{prop:free}
Let $w\colon V^2\to\C$ be one-bounded, where $V$ is a finite-dimensional vector space over $\F$. If $\Rnorm(w)\ge\epsilon>0$, then there are one-bounded functions $a,b$ on $V$ and a bilinear form $B$ on $V$ such that
\[
 \abs{\E_{x,y} w(x,y)\overline{a(x)b(y)\ep(B(x,y))}}
 \ge (\epsilon/2)^{C_0p^3}
\]
for an absolute constant $C_0$.
\end{proposition}

A simple example explains why this conclusion has only two one-variable factors. Let $w(x,y)=c(x+y)$ for a phase $c$. Then $\beta(w)=1$, irrespective of $c$. By contrast, substituting $z=x+y$ and $s=u+v$ gives
\[
 \Rnorm(w)^8=\E_{z,h,k,s}\Delta_h\Delta_k\Delta_s c(z)=\|c\|_{U^3(V)}^8.
\]
Thus an arbitrary phase in $x+y$ need no longer give a large average. To use \prop{prop:free} we will arrange in \sect{sec:lower} that the factor in the sum variable is already present in the function to which we apply it.

\subsection{Rectangles and additive quadruples}
We will use the following elementary inverse statement for the box norm twice.

\begin{lemma}[Fixing a corner]\label{lem:corner}
If $d\colon V^2\to\C$ is one-bounded, there are one-bounded functions $a,b$ such that
\[
 \abs{\E_{x,y}d(x,y)a(x)b(y)}\ge\|d\|_\bx^4.
\]
\end{lemma}
\begin{proof}
In the first expression for $\|d\|_\bx^4$ in \eqref{eq:rectangle}, choose $x',y'$ for which the absolute value of the inner mean over $x,y$ is at least the full average. Take $a(x)=\overline{d(x,y')}$ and $b(y)=\overline{d(x',y)}d(x',y')$.
\end{proof}

The next lemma is a consequence of polynomial Freiman--Ruzsa. We give the graph argument of \cite[Appendix~C, p.~31]{GGMT} in the form we need, keeping track of the dependence on $p$.

\begin{lemma}[Affine agreement]\label{lem:affine}
Let $V$ and $W$ be finite-dimensional $\F$-spaces. Let $\xi\colon A\to W$ be a map on a subset $A\subseteq V$. Suppose at least $\rho |V|^3$ quadruples in $A^4$ satisfy both
\[
 h_1+h_3=h_2+h_4,\qquad
 \xi(h_1)+\xi(h_3)=\xi(h_2)+\xi(h_4),
\]
where $0<\rho\le1$. Then some affine map $V\to W$ agrees with $\xi$ on a subset of $A$ of size at least $(\rho/2)^{C_1p^3}|V|$, for an absolute constant $C_1$.
\end{lemma}

\begin{proof}
Let $\Gamma\subseteq V\times W$ be the graph of $\xi$. The number of additive quadruples in $\Gamma$ lies between $\rho|V|^3$ and $|\Gamma|^3$. Thus $|\Gamma|\ge \rho^{1/3}|V|$, and the additive energy divided by $|\Gamma|^3$ is at least $\rho$. The Balog--Szemer\'edi--Gowers theorem \cite[Theorem~7.13.6]{Zhao} gives $\Gamma'\subseteq\Gamma$ with
\[
 |\Gamma'|\ge(\rho/2)^{O(1)}|V|,
 \qquad |\Gamma'+\Gamma'|\le(2/\rho)^{O(1)}|\Gamma'|.
\]
By \cite[Theorem~1.1]{GGMT}, at most $(2/\rho)^{O(p^3)}$ cosets of a subspace $H\le V\times W$ of size at most $|\Gamma'|$ cover $\Gamma'$. All implicit constants here are absolute.

Choose a coset containing $\alpha |V|$ points of $\Gamma'$, with $\alpha\ge(\rho/2)^{O(p^3)}$. Write $U$ for the projection of $H$ to $V$ and $K=\{w\in W:(0,w)\in H\}$. The graph projects injectively, so
\[
 |U|\ge\alpha|V|,\qquad |K|=|H|/|U|\le\alpha^{-1}.
\]
Choose a linear section $u\mapsto(u,L(u))$ of $H\to U$ and extend $L$ linearly to $V$. On the chosen coset the values of $w-L(h)$ lie in a single coset of $K$. One value occurs at least $\alpha^2 |V|$ times on the graph, as required.
\end{proof}

\subsection{Selecting a frequency for each shift}
Write $w_x(y)=w(x,y)$. For $h\in V$ define
\[
 d_{x,h}=w_{x+h}\overline{w_x},\qquad
 W(h,\xi)=\E_x|\widehat d_{x,h}(\xi)|^2,\qquad
 \widehat d(\xi)=\E_y d(y)\overline{\chi_\xi(y)}.
\]
Thus $W(h,\xi)$ measures how much of the horizontal difference at $h$ is captured by the same frequency $\xi$ across rows.

\begin{lemma}\label{lem:frequency}
If $w$ is one-bounded, then
\[
 \Rnorm(w)^8=\E_h\sum_{\xi\in V^*}W(h,\xi)^2,
 \qquad \sum_{\xi\in V^*}W(h,\xi)\le1.
\]
\end{lemma}
\begin{proof}
Differences commute. Averaging in the last shift first, the points $(x,y)$ and $(x+u,y+v)$ become independent, and hence
\[
 \Rnorm(w)^8
 =\E_{h,k}\abs{\E_{x,y}\Delta_{(0,k)}\Delta_{(h,0)}w(x,y)}^2.
\]
For each $h$, the expression inside the absolute value is
\[
 \E_{x,y}d_{x,h}(y+k)\overline{d_{x,h}(y)}
 =\sum_\xi W(h,\xi)\chi_\xi(k).
\]
Parseval in $k$ proves the identity. Parseval for each $d_{x,h}$ gives the inequality.
\end{proof}

If $\Rnorm(w)\ge\epsilon$, the lemma gives $\E_h\max_\xi W(h,\xi)\ge\epsilon^8$. It follows that for $\lambda=\epsilon^8/2$ we can choose $A\subseteq V$ and $\xi_h\in V^*$, $h\in A$, with
\begin{equation}\label{eq:chosen}
 |A|\ge\lambda |V|,\qquad W(h,\xi_h)\ge\lambda\quad(h\in A).
\end{equation}
We next show that these choices have many additive relations. A fourth moment of a translation operator detects the two relations in \lem{lem:affine}.

\begin{lemma}\label{lem:energy}
Under \eqref{eq:chosen}, the graph of $h\mapsto\xi_h$ on $A$ contains at least $\lambda^8|V|^3$ additive quadruples.
\end{lemma}

\begin{proof}
For $h\in A$ choose phases $m_h(x)$ such that
$m_h(x)\widehat d_{x,h}(\xi_h)=|\widehat d_{x,h}(\xi_h)|$. For $h\notin A$ put $m_h=0$ and choose $\xi_h$ arbitrarily. On $L^2(V)$ set
\[
 (L_y v)(x)=\E_h m_h(x)\overline{\chi_{\xi_h}(y)}v(x+h).
\]
For $w^y(x)=w(x,y)$ we have
\[
 \E_y\ip{L_yw^y}{w^y}
 =\E_h\one_A(h)\E_x|\widehat d_{x,h}(\xi_h)|
 \ge \E_h\one_A(h)W(h,\xi_h)\ge\lambda^2.
\]
Here we used $|\widehat d_{x,h}|\le1$. Since $\|w^y\|_2\le1$, taking fourth powers gives
\[
 \lambda^8\le\E_y\|L_y\|_{\op}^4
 \le\E_y\tr\big((L_y L_y^*)^2\big).
\]
Expand the four operators in the trace. For a fixed quadruple of shifts in $A$ the product translates by $h_1-h_2+h_3-h_4$, so its diagonal vanishes unless this sum is zero. Its dependence on $y$ is through the character with frequency $-\xi_{h_1}+\xi_{h_2}-\xi_{h_3}+\xi_{h_4}$. Averaging in $y$ forces this to vanish as well. Each surviving quadruple contributes in absolute value at most $|V|^{-4}|V|$, since each diagonal entry before normalization has modulus at most one. This proves the claim.
\end{proof}

\begin{proof}[Proof of \prop{prop:free}]
Apply \lem{lem:affine} with $\rho=\lambda^8$ to the graph in \lem{lem:energy}. On a subset of $A$ of density at least $(\lambda^8/2)^{C_1p^3}$ in $V$ we have $\xi_h=L(h)+\xi_0$, with $L\colon V\to V^*$ linear. Define
\[
 B(x,y)=L(x)(y),\qquad q(x,y)=w(x,y)\ep(-B(x,y)).
\]
Removing $B$ leaves the same frequency $\xi_0$ in the selected row differences. Indeed,
\begin{align*}
 \lambda(\lambda^8/2)^{C_1p^3}
 &\le \E_h W(h,L(h)+\xi_0)\\
 &=\E_{x,x'}\abs{\E_y q(x',y)\overline{q(x,y)}\overline{\chi_{\xi_0}(y)}}^2\\
 &=\E_{y,y'}\chi_{\xi_0}(y'-y)
             \abs{\E_x q(x,y)\overline{q(x,y')}}^2\\
 &\le \|q\|_\bx^4 .
\end{align*}
The last step uses the triangle inequality and \eqref{eq:rectangle} with the coordinates interchanged. Apply \lem{lem:corner} to $q$. Since $\lambda=\epsilon^8/2$, the displayed lower bound is at least $(\epsilon/2)^{C_0p^3}$ for a suitable absolute $C_0$.
\end{proof}

\section{Shifts on a cycle}\label{sec:cycle}

We begin the proof of \prop{prop:lower} by passing from the cube average to a single average of weighted translates of $f$. The weights must have a particular dependence on the translation parameters. This dependence will let us join two copies of the average in \lem{lem:double}.

\subsection{Weighted translations}
Let $L$ be a subgroup of $V^2$. For functions on $V^2$ put
\[
 D_L(v)^8=\E_{s\in L}\|\Delta_s v\|_\bx^4 .
\]
The two cases we use are $L=\{(t,-t):t\in V\}$, for which $D_L(v)^8=\beta(v)$, and $L=V^2$, for which $D_L(v)=\Rnorm(v)$.

\begin{lemma}\label{lem:box}
Suppose $u$ is one-bounded. For each $s\in L$ let $m_s,n_s$ be one-bounded functions of one variable, and set
\[
 (Tu)(a,b)=\E_{s\in L}m_s(a)n_s(b)u(a+s_1,b+s_2).
\]
Then $|\ip{Tu}v|\le D_L(v)$ for every $v$. Moreover, given $u$, one can choose the weights so that $|\ip{Tu}u|\ge D_L(u)^8$.
\end{lemma}

\begin{proof}
Put $P=a+s_1$ and $Q=b+s_2$. Then $P,Q,s$ are independent. In the average
\[
 \E_{P,Q,s}u(P,Q)m_s(P-s_1)n_s(Q-s_2)\overline{v(P-s_1,Q-s_2)},
\]
the first three factors omit $s,Q,P$, respectively.

We use the box Cauchy--Schwarz inequality. Apply Cauchy--Schwarz in $(P,Q)$ to remove $u$ and expand the square using independent $s,s'$. Next apply it in $(P,s,s')$ to remove both factors of $m$, introducing $Q,Q'$. Finally apply it in $(Q,Q',s,s')$ to remove the four factors of $n$, introducing $P,P'$. The eighth power of the original modulus is bounded by the cube average of $v$ with base point $(P-s_1,Q-s_2)$ and increments
\[
 (P'-P,0),\qquad (0,Q'-Q),\qquad s-s'.
\]
These increments and the base point are independent and uniform in their respective spaces. The bound is therefore $D_L(v)^8$.

For the other assertion apply \lem{lem:corner} to $d=\Delta_s u$ separately for each $s$. Multiply one weight by a constant phase so that the resulting correlation is nonnegative. Averaging over $s$ gives the desired choice.
\end{proof}

\subsection{The triangle}
We identify $G^2$ with the triples $(x,y,z)$ satisfying $x+y+z=0$, where $z=-x-y$. Each of the three shifts changes just two labels. In the ordered pair of labels shown below the change is $(t,-t)$.
\[
 \begin{array}{c|ccc}
 \text{shift in }(x,y)&(t,0)&(0,t)&(t,-t)\\ \hline
 \text{pair of labels}&(x,z)&(y,z)&(x,y)
 \end{array}
\]
In each column the other two directions translate the two chosen labels separately, up to sign. Thus $\beta$ has the same expression in any of these coordinate systems.

We describe the class of operators that results from using all three columns. We use a general index set because it will grow as the argument proceeds.

\begin{definition}\label{def:cycle}
For a finite set $I$ with $|I|\ge3$, let
\[
 \Omega_I=\left\{w\in G^I:\sum_{i\in I}w_i=0\right\},
\]
with uniform measure. Choose a directed cycle visiting each $i\in I$ once, and assign independent uniform $t_e\in G$ to its edges. At $i$, denote the incoming and outgoing parameters by $t_i^-$ and $t_i^+$, respectively, and write
\[
 r_i=(t_i^-,t_i^+),\qquad h_i=t_i^- - t_i^+ .
\]
A \emph{cycle operator} is an operator of the form
\begin{equation}\label{eq:cycle}
  (\T F)(w)=\E_{(t_e)}\left(\prod_{i\in I}a_{i,r_i}(w_i)\right) F(w+h),
\end{equation}
where $|a_{i,r_i}|\le1$. In particular the weight at $i$ may depend on the two incident parameters and on $w_i$ alone.
\end{definition}

The net shift $h$ is uniform on $\Omega_I$. More precisely, for any fixed edge $e_0$, the map $(t_e)\mapsto (h,t_{e_0})$ is a bijection onto $\Omega_I\times G$. Starting from $t_{e_0}$, subtract each $h_i$ in turn to recover the next parameter. The last equation holds because $\sum_i h_i=0$.

\begin{lemma}[Initial triangle]\label{lem:triangle}
Suppose $|f|\le1$ and $\beta(f)\ge\delta$. For $F_0(x,y,z)=f(x,y)$ on the triples of sum zero, there is a cycle operator $\T_0$ such that
\[
 \|\T_0 F_0\|_2\ge\delta^{256}.
\]
\end{lemma}

\begin{proof}
For any one of the three pairs of labels, choose $T$ by the second assertion of \lem{lem:box} for the current one-bounded function $u$. Applying the first assertion with $v=Tu$ gives
\[
 \beta(u)\le|\ip{Tu}u|\le\|Tu\|_2,\qquad
 \|Tu\|_2^2\le\beta(Tu)^{1/8}.
\]
Consequently $\beta(Tu)\ge\beta(u)^{16}$, and $Tu$ remains one-bounded.

Use the pairs $(x,y),(x,z),(y,z)$ in succession, choosing the weights afresh each time. After two steps the cube average is at least $\delta^{16^2}$. The first inequality at the third step gives the claimed norm bound.

To identify the composition, orient the three edges cyclically, replacing a parameter by its negative when necessary. Each label is translated only by the two edges meeting it. Thus any weight evaluated at an already translated label still depends only on the original label and the two incident parameters. Multiplying the weights at each label gives \eqref{eq:cycle}.
\end{proof}

\subsection{Doubling at one coordinate}
Fix $i\in I$ and write $w=(s,v)$ with $s=w_i$. On the fiber
\[
 \Omega(s)=\left\{v\in G^{I\setminus\{i\}}:\sum_{j\ne i}v_j=-s\right\}
\]
write $F_s(v)=F(s,v)$. Take two disjoint copies of $I\setminus\{i\}$, with union $I'$. Define a function $F'$ on $\Omega_{I'}$ by
\begin{equation}\label{eq:double}
 F'(v,-v')=F_s(v)\overline{F_s(v')},\qquad v,v'\in\Omega(s).
\end{equation}
Here $s$ is uniquely determined by the first half of the new point. Choosing $s$ uniformly and then choosing $v,v'$ independently and uniformly on $\Omega(s)$ gives uniform measure on $\Omega_{I'}$. We call \eqref{eq:double} \emph{doubling at $i$}. The minus sign on $v'$ ensures that the new labels sum to zero.

\begin{lemma}[Doubling]\label{lem:double}
For any cycle operator $\T$ on $\Omega_I$ and any $i\in I$, there is a cycle operator $\T'$ on $\Omega_{I'}$ for which
\[
 \|\T' F'\|_2\ge\|\T F\|_2^2.
\]
\end{lemma}

\begin{proof}
We first remove the weight at $i$. Denote the two parameters there by $r=(\alpha,\gamma)$, so that $h_i=\alpha-\gamma$. Holding them fixed, put
\[
 G_{s,r}(v)=
 \E\left[\left(\prod_{j\ne i}a_{j,r_j}(v_j)\right)
 F_{s+\alpha-\gamma}(v+h_{\ne i})\ \middle|\ r_i=r\right].
\]
Then $(\T F)(s,v)=\E_r a_{i,r}(s) G_{s,r}(v)$. Consider the kernel
\[
 K_s(v,v')=\E_r G_{s,r}(v)\overline{G_{s,r}(v')}.
\]
It acts on functions on $\Omega(s)$ by averaging in $v'$. For every unit vector $b$ on this space, Cauchy--Schwarz gives
\[
 |\ip{(\T F)(s,\cdot)}b|^2
 \le\E_r|\ip{G_{s,r}}b|^2
 =\ip{K_sb}b
 \le\|K_s\|_{L^2(v,v')}.
\]
Taking the supremum in $b$, averaging in $s$, and using Cauchy--Schwarz once more, we obtain
\begin{equation}\label{eq:kernel}
 \|\T F\|_2^2\le \E_s\|K_s\|_{L^2(v,v')}
 \le \big(\E_{s,v,v'}|K_s(v,v')|^2\big)^{1/2}.
\end{equation}

It remains to show that $K_s(v,v')=(\T'F')(v,-v')$ for a cycle operator. In the expansion of $K_s$, the two copies share $\alpha,\gamma$ and have independent parameters on every other edge. Suppose the old cycle contains $L\to i\to R$. Delete $i$ from each copy and reverse the second remaining path. Add the edge $L\to L'$ with parameter $\alpha$ and the edge $R'\to R$ with parameter $\gamma$, as in Figure~\ref{fig:cycle}. The result is a single directed cycle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,thick,
 pt/.style={circle,draw,inner sep=0pt,minimum size=18pt,fill=white,font=\small},
 arr/.style={postaction={decorate},decoration={markings,mark=at position .53 with {\arrow{Stealth[length=2.2mm]}}}}]
 \node[pt] (a) at (0,0) {$L$};
 \node[pt] (b) at (1.7,0) {$i$};
 \node[pt] (c) at (3.4,0) {$R$};
 \draw[->] (a)--node[above]{$\alpha$}(b);
 \draw[->] (b)--node[above]{$\gamma$}(c);
 \draw[arr] (c) to[out=-75,in=-105,looseness=1.03] node[pos=.5,below,font=\small]{remaining path} (a);
 \node at (5.25,-.6) {\Large$\longrightarrow$};
 \node[pt] (l) at (7.4,0) {$L$};
 \node[pt] (r) at (11,0) {$R$};
 \node[pt] (ll) at (7.4,-1.55) {$L'$};
 \node[pt] (rr) at (11,-1.55) {$R'$};
 \draw[arr] (r)--node[above,font=\small]{first path}(l);
 \draw[arr] (ll)--node[below,font=\small]{reversed second path}(rr);
 \draw[->] (l)--node[left]{$\alpha$}(ll);
 \draw[->] (rr)--node[right]{$\gamma$}(r);
\end{tikzpicture}
\caption{Doubling at $i$. Each horizontal path on the right carries its own edge parameters. The two vertical edges carry the shared parameters.}\label{fig:cycle}
\end{figure}

The net shifts are $h_{\ne i}$ in the first copy and $-h'_{\ne i}$ in the second, where $h'$ denotes the shifts before reversal. In the original coordinates both copies therefore use the same new value $s+\alpha-\gamma$ at the deleted index. The two translated functions combine to give
\[
 F'\big(v+h_{\ne i},-v'-h'_{\ne i}\big).
\]
At a primed index the new weight is the conjugate of the old one evaluated at the negative label, with the two incident parameters interchanged. It still has the prescribed dependence. This identifies the kernel, and \eqref{eq:kernel} proves the lemma.
\end{proof}

\section{The lower bound for tensor powers}\label{sec:lower}

An unrestricted translation of $m$ pairs requires $2m$ independent increments. A cycle on $2m$ labels supplies only $2m-1$, because the increments sum to zero. We will retain two extra labels throughout the doubling argument. They allow all the pair increments to vary freely. The price is that the weight at the last label can depend on both $X$ and $Y$. We will separate these variables by restricting two sums.

\subsection{The two extra labels}
Write $f_+=f$ and $f_-=\overline f$. For signs $\sigma=(\sigma_1,\ldots,\sigma_m)$ and $X=(x_1,\ldots,x_m)\in G^m$, write
\[
 s_\sigma(X)=\sum_{j=1}^m\sigma_j x_j.
\]
A list of $2m+2$ labels of sum zero can be parametrized by
\begin{equation}\label{eq:labels}
 (\sigma_1 x_1,\sigma_1 y_1,\ldots,\sigma_m x_m,\sigma_m y_m,t,u),
 \qquad u=-t-s_\sigma(X+Y).
\end{equation}
Thus $X,Y,t$ vary independently. We call $t,u$ the endpoints, and we write functions of the labels in the coordinates $(X,Y,t)$. The order of display in \eqref{eq:labels} need not agree with the order around the cycle.

\begin{lemma}\label{lem:endpoints}
Suppose $|f|\le1$ and $\beta(f)\ge\delta>0$. For each power of two $m\ge1$ there are signs $\sigma_j$, one-bounded functions $W_t$ on $G^m$ and a cycle operator $\T_m$ on the labels \eqref{eq:labels} such that
\begin{equation}\label{eq:shape}
 F_m(X,Y,t)=W_t(X+Y)\prod_{j=1}^m f_{\sigma_j}(x_j,y_j)
 \quad\text{satisfies}\quad
 \|\T_m F_m\|_2\ge\delta^{512m}.
\end{equation}
For $m\ge2$ there are equally many signs of each kind.
\end{lemma}

\begin{proof}
Begin with the triangle of \lem{lem:triangle} and double at $z$. If the other two labels of the second copy before negation are $x,y$, the first two labels of the first copy must sum to $x+y$. Write them as $t,x+y-t$. This gives the four labels
\[
 (-x,-y,t,x+y-t)
\]
and the function
\[
 F_1(x,y,t)=\overline{f(x,y)}\,f(t,x+y-t).
\]
In particular the extra factor depends only on $t$ and $x+y$. The norm bound follows from \lem{lem:double}.

Suppose we have constructed $F_m$. Double at $u$, using coordinates $X',Y',t'$ for the second copy before negating its labels. The requirement that $u$ agree in the two copies is
\[
 -t-s_\sigma(X+Y)=-t'-s_\sigma(X'+Y').
\]
Thus $X,Y,X',Y',t$ are free and
\begin{equation}\label{eq:endpoint-update}
 t'=t+s_\sigma(X+Y)-s_\sigma(X'+Y').
\end{equation}
The new endpoints are $t,-t'$ and the new signs are $(\sigma,-\sigma)$. The new function is
\[
 F_m(X,Y,t)\overline{F_m(X',Y',t')}.
\]
By \eqref{eq:endpoint-update} the product $W_t(X+Y)\overline{W_{t'}(X'+Y')}$ is a one-bounded function of $t$ and the new sum vector $(X+Y,X'+Y')$. This proves the required form with $2m$ pairs. The norm bound squares by \lem{lem:double}.
\end{proof}

\subsection{Fixing the endpoints}
We isolate the step that converts a cycle average into an average of unrestricted translates. At this point only the coordinates \eqref{eq:labels} matter.

\begin{lemma}\label{lem:slice}
Let $F$ be any one-bounded function of the labels \eqref{eq:labels}, and let $\T$ be a cycle operator on these labels. There exists a one-bounded function $H$ on $G^m\times G^m$ with
\begin{equation}\label{eq:mass}
 \Rnorm(H)\ge\|H\|_2^2\ge N^{-2}\|\T F\|_2^2
\end{equation}
and a representation
\begin{equation}\label{eq:representation}
 H(X,Y)=\E_{U,V,t',j} A_{U,V,t',j}(X)B_{U,V,t',j}(Y)
                  F(X+U,Y+V,t'),
\end{equation}
where $U,V\in G^m$ and $t',j\in G$ are independent and uniform, and $A,B$ are one-bounded.
\end{lemma}

\begin{proof}
The weight at $u=-t-s_\sigma(X)-s_\sigma(Y)$ is the only one that might mix $X$ and $Y$ once $t$ and the edge parameters are fixed. Choose $t_*,a_*,b_*\in G$ such that the conditional mean of $|\T F|^2$ given
\[
 t=t_*,\qquad s_\sigma(X)=a_*,\qquad s_\sigma(Y)=b_*
\]
is at least $\|\T F\|_2^2$. Define
\[
 H(X,Y)=\one_{s_\sigma(X)=a_*}\one_{s_\sigma(Y)=b_*}
                   (\T F)(X,Y,t_*).
\]
The two indicators have joint mean $N^{-2}$, since the maps to the two sums are surjective and $X,Y$ are independent. This proves the second inequality in \eqref{eq:mass}. Fixing $t_*$ costs no density, because $t$ is absent from the domain of $H$.

To see \eqref{eq:representation}, specify the net shifts at the pairs by $(\sigma_i U_i,\sigma_i V_i)$, and at the first endpoint by $t'-t_*$. The shift at the last endpoint is then forced. By the bijection following Definition~\ref{def:cycle}, the edge parameters are equivalently specified by $U,V,t'$ and one free edge parameter $j$, with the distribution stated in the lemma. This change of variables is independent of $X,Y$.

For fixed parameters, all weights at the pairs split into a product of a function of $X$ and a function of $Y$. Both endpoint weights are constant on the support of the indicators. Absorb those constants and the two indicators into the two functions. This proves \eqref{eq:representation} on the entire domain, including the points where an indicator vanishes.

Finally, for each fixed $t',j$ the average in $U,V$ is a weighted translation of $F(\cdot,\cdot,t')$ as in \lem{lem:box}, with shift group $G^m\times G^m$. Thus $|\ip{H}{w}|\le\Rnorm(w)$ for every $w$. Set $w=H$ to finish.
\end{proof}

\begin{proof}[Proof of \prop{prop:lower}]
Set $m=2r$. Apply \lem{lem:slice} to $F_m,\T_m$ from \lem{lem:endpoints}. Then
\[
 \Rnorm(H)\ge N^{-2}\delta^{1024m}=N^{-2}\delta^{2048r}.
\]
By \prop{prop:free}, $H$ correlates with a test of the form $a(X)b(Y)\ep(B(X,Y))$ at least as well as the right-hand side of \eqref{eq:lower}.

Expand $H$ using \eqref{eq:representation}. By the triangle inequality we may fix $U,V,t',j$ and retain this lower bound. Change variables to $X+U,Y+V$. The identity
\[
 B(X-U,Y-V)=B(X,Y)-B(X,V)-B(U,Y)+B(U,V)
\]
shows that the additional terms can be absorbed into the factors in $X$ and $Y$. Inserting \eqref{eq:shape}, we have obtained a correlation of the same size between
\[
 \prod_{i=1}^{m} f_{\sigma_i}(x_i,y_i)
 \quad\text{and}\quad
 a_1(X)b_1(Y)c_1(X+Y)\ep(B(X,Y)),
\]
where $c_1=\overline{W_{t'}}$ and $a_1,b_1$ are one-bounded.

Exactly $r$ of the signs are negative. Fix those pairs by averaging and the triangle inequality. The factors $\overline{f(x_i,y_i)}$ at the fixed pairs are constants of modulus at most one and may be dropped. The restricted bilinear form differs from a bilinear form on the remaining pairs by a constant and two linear terms. Absorb these as before. The remaining correlation is a test for $f^{\otimes r}$, as desired.
\end{proof}

\section{Separating the bilinear phase}\label{sec:rank}

We begin the proof of \prop{prop:upper}. Throughout this section $r$ may be any positive integer. For a function $g$ of two variables on a common vector space, write
\[
 \Lambda(g)=\max_{|a|,|b|,|c|\le1}
 \abs{\E_{x,y}g(x,y)a(x)b(y)c(x+y)} .
\]
Thus $\tau(f)=\max_B\Lambda(f\ep(-B))$. For functions $g_1,\dots,g_r$ on $G^2$, the tensor product $\bigotimes_i g_i$ denotes the function $\prod_i g_i(x_i,y_i)$ on $G^r\times G^r$. In $\Lambda(\bigotimes_i g_i)$ each of the three test functions has domain $G^r$.

\begin{proposition}\label{prop:separate}
Let $f$ be one-bounded. There exist bilinear forms $B_1,\ldots,B_r$ on $G$ such that, with $g_i=f\ep(-B_i)$,
\begin{equation}\label{eq:separate}
 \eta_r^{25}\le D_r^3\Lambda\left(\bigotimes_{i=1}^r g_i\right).
\end{equation}
\end{proposition}

To explain the difficulty, write a general bilinear form on $G^r$ in blocks as
\[
 M(X,Y)=\sum_{i,j=1}^r x_i^{\mathsf T} M_{ij} y_j .
\]
A diagonal block presents no problem, since it can be included in $B_i$. The sum of the off-diagonal terms can have large rank even in a permutation-invariant form. For example, suppose $n$ is even and take $M(X,Y)=B(\sum_i x_i,\sum_i y_i)$ with $B$ a nondegenerate alternating form. This matrix has rank $n$. Deleting the diagonal blocks leaves a matrix of rank at least $(r-1)n$, since on the subspace $\sum_i y_i=0$ it acts as $r$ copies of $-B$. We are free to choose the diagonal blocks of the error. This freedom is essential to the argument.

\subsection{An estimate for alternating forms}
We start by bounding the extent to which the three one-variable factors can cancel a bilinear phase. By \eqref{eq:symmetric} no bound in terms of rank alone is possible for general bilinear forms.

\begin{lemma}\label{lem:skew}
Let $E$ be an alternating form of rank $d$ on $V$. Then
\[
 \Lambda(\ep(E))\le p^{-d/4}.
\]
\end{lemma}

\begin{proof}
On $L^2(V)$ define two families of unitary operators by
\[
 U_x\ph(y)=\ep(E(x,y))\ph(y+x),\qquad
 V_h\ph(y)=\ep(-E(h,y))\ph(y+h).
\]
For a one-bounded function $a$ let $S=\E_x a(x)U_x$. The mean to be estimated is $\ip{Sc}{\overline b}$. It suffices to bound the operator norm of $S$. Since distinct translations have disjoint matrix supports,
\begin{equation}\label{eq:trace-skew}
 \tr(S^*S)=|V|^{-2}\sum_x |a(x)|^2\tr(U_x^*U_x)
           =\E_x|a(x)|^2\le1 .
\end{equation}
We will use the $V_h$ to show that each eigenvalue of $S^*S$ has large multiplicity.

Indeed, alternation gives $U_x V_h=V_h U_x$, so each eigenspace of $S^*S$ is invariant under every $V_h$. Direct multiplication also gives
\begin{equation}\label{eq:commutator}
 V_h V_k=\ep(E(h,k)) V_{h+k}
        =\ep(2E(h,k))V_k V_h.
\end{equation}
Fix an eigenspace $\sH$ of positive dimension and choose one representative $h$ of each coset of
$\rad(E)=\{h:E(h,\cdot)=0\}$. The restrictions of the corresponding $V_h$ to $\sH$ are pairwise orthogonal in the Hilbert--Schmidt inner product. To see this, take distinct representatives $h,k$. Since $p$ is odd, there is some $\ell$ with $2E(\ell,k-h)\ne0$. Conjugating $V_h^*V_k$ by $V_\ell$ multiplies it by $\ep(2E(\ell,k-h))$. Its trace on $\sH$ must therefore be zero.

There are $p^d$ such orthogonal operators on $\sH$, so $(\dim\sH)^2\ge p^d$. Applying \eqref{eq:trace-skew} to the largest eigenvalue of $S^*S$ gives $\|S\|_{\op}^2\le p^{-d/2}$.
\end{proof}

\begin{remark}[The cocycle in the argument]
For any bilinear $B$, the phase $\omega(x,y)=\ep(B(x,y))$ satisfies
\[
 \omega(x,y)\omega(x+y,z)=\omega(y,z)\omega(x,y+z).
\]
Thus $\omega$ is a $2$-cocycle. Multiplication by a coboundary $q(x)q(y)\overline{q(x+y)}$ leaves $\Lambda$ unchanged. Formula \eqref{eq:symmetric} uses this freedom to remove the symmetric part of $B$. For the remaining alternating form $E$, the ratio $\omega(h,k)/\omega(k,h)$ is precisely the commutator in \eqref{eq:commutator}. The multiplicity argument turns this identity into a rank estimate.
\end{remark}

\subsection{Permutation symmetry and ranks across partitions}
Take a maximizing test
\[
 T(X,Y)=a(X)b(Y)c(X+Y)W(X,Y),\qquad W=\ep(M),
\]
for $\eta_r$, with $M$ alternating as in \sect{sec:intro}. For $I\sqcup J=[r]=\{1,\ldots,r\}$, let $M_{I,J}$ consist of the block rows in $I$ and block columns in $J$. We allow empty parts, in which case the corresponding rank is zero.

\begin{lemma}\label{lem:cut}
For every partition $I\sqcup J=[r]$,
\begin{equation}\label{eq:cut}
 \eta_r^8\le D_r p^{-2\rank M_{I,J}}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\Pi$ be the orthogonal projection given by averaging over simultaneous permutations of the pairs $(x_i,y_i)$. For a function $u$ write $u^\pi$ for the permuted function. We first transfer the lower bound for $\|\Pi T\|_2$ to one for $\|\Pi W\|_2$.

Since $\Pi$ fixes $f^{\otimes r}$ and $\|f^{\otimes r}\|_2\le1$, we have $\eta_r\le\|\Pi T\|_2$. Put $d_\pi=\rank(M-M^\pi)$. Expanding the projection gives
\begin{align}
 \eta_r^2
 &\le \|\Pi T\|_2^2
 =\E_\pi\ip{T}{T^\pi}
 \le \E_\pi p^{-d_\pi/4} \notag\\
 &\le \left(\E_\pi p^{-d_\pi}\right)^{1/4}
 =\|\Pi W\|_2^{1/2}. \label{eq:symm}
\end{align}
For the first estimate on the mean we used \lem{lem:skew} on $M-M^\pi$, since the other factors in $T\overline{T^\pi}$ still depend only on $X,Y,X+Y$ separately. For the last identity we used $\ip{W}{W^\pi}=p^{-d_\pi}$, by summing first over $Y$.

Now fix $I,J$ and regard $W$ as a kernel between the variables $(X_I,Y_I)$ and $(X_J,Y_J)$, with probability measure on each side. Multiplication by a phase on either side preserves its operator norm. We may therefore remove the two diagonal blocks $M_{I,I}$ and $M_{J,J}$. The remaining phase is a bicharacter with matrix
\[
 \begin{pmatrix}
 0 & M_{I,J}\\ M_{J,I}^{\mathsf T} & 0
 \end{pmatrix}.
\]
Its rank is $2R$, where $R=\rank M_{I,J}$, because $M_{J,I}^{\mathsf T}=-M_{I,J}$. A bicharacter of rank $d$ has kernel operator norm $p^{-d/2}$. Indeed the kernel of the product with its adjoint is the indicator that the two row variables lie in the same coset of the left nullspace. Each coset has measure $p^{-d}$, so this product is $p^{-d}$ times an orthogonal projection. It follows that the kernel $W$ has operator norm $p^{-R}$.

Let $\Pi_I$ average over permutations of the pairs in $I$ alone. The symmetric functions on the $I$ variables have dimension $D_{|I|}$, since a permutation orbit is a multiset of $|I|$ elements of $G^2$. Choose an orthonormal basis $e_1,\dots,e_{D_{|I|}}$ for these functions. With $z_I=(X_I,Y_I)$ and $z_J=(X_J,Y_J)$ we have
\[
 \|\Pi_I W\|_2^2
 =\sum_{\nu=1}^{D_{|I|}}\E_{z_J}
    \abs{\E_{z_I} W(z_I,z_J)\overline{e_\nu(z_I)}}^2
 \le D_{|I|}p^{-2R}.
\]
The range of $\Pi$ lies in that of $\Pi_I$. Combining this estimate with \eqref{eq:symm} and $D_{|I|}\le D_r$ proves \eqref{eq:cut}.
\end{proof}

\subsection{Choosing the diagonal blocks}
We need the following elementary completion lemma. Its bound is independent of the number and size of the blocks.

\begin{lemma}\label{lem:completion}
Let $M$ be a square matrix over a field with the same block partition of its rows and columns. Put $R=\max_{I\sqcup J=[r]}\rank M_{I,J}$. There exist square matrices $B_i$ of the respective block sizes such that
\[
 M=\diag(B_1,\ldots,B_r)+L,\qquad \rank L\le 6R.
\]
\end{lemma}

\begin{proof}
Choose a partition attaining $R$ and consider the block $M_{I,J}$. Choose $R$ basis rows, with $r_i$ in block row $i\in I$. We first complete the diagonal blocks on the $I$ side.

Fix $i\in I$ and write $I'=I\setminus\{i\}$. The chosen rows outside $i$ remain independent, whereas moving $i$ to the column side cannot increase the maximum rank. Thus
\[
 \rank M_{I',J}\ge R-r_i,\qquad
 \rank M_{I',J\cup\{i\}}\le R .
\]
Modulo the column space of $M_{I',J}$, the columns of $M_{I',i}$ span a space of dimension at most $r_i$. Express them in terms of columns of $M_{I',J}$ and at most $r_i$ extra vectors. Lift these expressions to the rows in $I$ by using the corresponding columns of $M_{I,J}$ and extending the extra vectors by zero on $i$. The new entries prescribe the diagonal block $L_{i,i}$ and preserve every entry of $M_{I',i}$.

After doing this for all $i\in I$, the columns of $L_{I,I}$ lie in the column space of $M_{I,J}$ enlarged by at most $\sum_{i\in I}r_i=R$ dimensions. Hence $\rank L_{I,I}\le2R$. To complete $L_{J,J}$, apply the same construction to $M^{\mathsf T}$ with the roles of $J,I$ interchanged, then transpose back. The relevant block is $M_{I,J}^{\mathsf T}$ and still attains $R$. The two unchanged cross blocks have rank at most $R$ each. Adding the four rank bounds gives $\rank L\le6R$. Take $B_i=M_{i,i}-L_{i,i}$.
\end{proof}

\begin{proof}[Proof of \prop{prop:separate}]
We may assume $\eta_r>0$. Use the maximizing test above and write $M=\diag(B_1,\ldots,B_r)+L$ as in \lem{lem:completion}. The $B_i$ need not be alternating. By \lem{lem:cut},
\[
 p^{\rank L}\le p^{6R}\le D_r^3\eta_r^{-24}.
\]
Grouping the values of $X$ according to the linear functional $L(X,\cdot)$ gives
\begin{equation}\label{eq:split-L}
 \ep(-L(X,Y))=
 \sum_{\xi\in\operatorname{im}(X\mapsto L(X,\cdot))}
  \one_{L(X,\cdot)=\xi}\,\overline{\chi_\xi(Y)} .
\end{equation}
Each term has a factor in $X$ and a factor in $Y$. Insert \eqref{eq:split-L} into $\ip{f^{\otimes r}}{T}$ and use the triangle inequality. Absorbing the two factors in each term into the test gives
\[
 \eta_r\le p^{\rank L}\Lambda\left(\bigotimes_i \big(f\ep(-B_i)\big)\right)
 \le D_r^3\eta_r^{-24}\Lambda\left(\bigotimes_i \big(f\ep(-B_i)\big)\right).
\]
Rearranging gives \eqref{eq:separate}.
\end{proof}

\section{Returning to one copy}\label{sec:upper}

The bilinear forms in \prop{prop:separate} act on individual pairs. The remaining test functions $a(X),b(Y),c(X+Y)$ can still couple all the copies. Our last task is to bound the gain from allowing these dependencies. We will prove that, for arbitrary one-bounded $g_i$ on $G^2$,
\begin{equation}\label{eq:rep-lambda}
 \Lambda\left(\bigotimes_{i=1}^r g_i\right)
 \le \prod_{i=1}^r \Lambda(g_i)^{1/8}.
\end{equation}
It is important here that the $g_i$ may differ, since the diagonal blocks chosen in \sect{sec:rank} may differ.

\subsection{The tensor inequality}
Let $P$ be a positive semidefinite operator on a tensor product of finite-dimensional complex Hilbert spaces $\sH\otimes\sK$. Define
\[
 h(P)=\max_{\|u\|=\|v\|=1}\ip{P(u\otimes v)}{u\otimes v}.
\]
In a product of several operators we always regroup the spaces by side. Thus if $P_i$ acts on $\sH_i\otimes\sK_i$, the maximum for $h(\bigotimes_i P_i)$ is over arbitrary unit vectors
\[
 u\in\bigotimes_i \sH_i,\qquad v\in\bigotimes_i \sK_i.
\]
Only the separation between $u$ and $v$ is imposed. The vectors $u,v$ will encode the functions $a(X),b(Y)$.

\begin{theorem}[Nilsson {\cite[Theorem~1]{Nilsson}}]\label{thm:nilsson}
If $0\le P_i\le I$ on $\sH_i\otimes\sK_i$ for $1\le i\le r$, then
\begin{equation}\label{eq:nilsson}
 h\left(\bigotimes_{i=1}^r P_i\right)\le\prod_{i=1}^r h(P_i)^{1/2}.
\end{equation}
\end{theorem}

The estimate \eqref{eq:nilsson} follows from equations (1) and (2) of \cite{Nilsson}. The quantity $g(P)=h(P\otimes\overline P)^{1/2}$ is multiplicative on positive operators, with conjugation in a product basis, and
$h(P)\le g(P)\le h(P^2)^{1/2}$. Now $P_i^2\le P_i$ and $h$ is monotone. We include a direct proof of \thm{thm:nilsson} in \app{app:tensor}.

\subsection{A trilinear form}
To apply \thm{thm:nilsson}, replace the pointwise constraints by normalized $L^2$ constraints. Put
\[
 \Lambda_2(g)=\max_{\|a\|_2,\|b\|_2,\|c\|_2\le1}
 \abs{\E_{x,y}g(x,y)a(x)b(y)c(x+y)} .
\]

\begin{lemma}\label{lem:hilbert}
For one-bounded $g_1,\ldots,g_r$ on $G^2$ we have
\[
 \Lambda_2\left(\bigotimes_i g_i\right)\le\prod_i\Lambda_2(g_i)^{1/2}.
\]
\end{lemma}

\begin{proof}
Use counting measure on the Euclidean space $\ell^2(G)$, with standard orthonormal basis $(e_x)_{x\in G}$. Associate to $g$ the map
\[
 T_g\colon\ell^2(G)\otimes\ell^2(G)\longrightarrow\ell^2(G),
 \qquad T_g(e_x\otimes e_y)=N^{-1/2}g(x,y)e_{x+y}.
\]
Distinct rows have disjoint support, and the squared norm of row $s$ is $N^{-1}\sum_x|g(x,s-x)|^2\le1$. Hence $P_g=T_g^*T_g$ is a positive contraction.

If $a,b,c$ have normalized $L^2$ norm at most one, the corresponding vectors $a/\sqrt N,b/\sqrt N,\overline c/\sqrt N$ have Euclidean norm at most one. Moreover,
\[
 \left\langle T_g\left(\frac{a}{\sqrt N}\otimes\frac{b}{\sqrt N}\right),
                     \frac{\overline c}{\sqrt N}\right\rangle
 =\frac1{N^2}\sum_{x,y}g(x,y)a(x)b(y)c(x+y).
\]
Optimizing first over $c$ gives $\Lambda_2(g)^2=h(P_g)$. With our regrouping of tensor factors, the map for $\bigotimes_i g_i$ on $G^r$ is precisely $\bigotimes_i T_{g_i}$. It follows that
\[
 \Lambda_2\left(\bigotimes_i g_i\right)^2
 =h\left(\bigotimes_i P_{g_i}\right)
 \le\prod_i h(P_{g_i})^{1/2}=\prod_i\Lambda_2(g_i),
\]
by \thm{thm:nilsson}.
\end{proof}

\begin{lemma}\label{lem:interp}
For every one-bounded $g$ one has $\Lambda(g)\le\Lambda_2(g)\le\Lambda(g)^{1/4}$.
\end{lemma}

\begin{proof}
The first inequality follows from the normalization of the norms. For the second, observe that
\begin{equation}\label{eq:holder}
 \abs{\E_{x,y}g(x,y)a(x)b(y)c(x+y)}
 \le\|a\|_{3/2}\|b\|_{3/2}\|c\|_{3/2}.
\end{equation}
Indeed, apply H\"older with exponents $3,3,3$ to
\[
 |a(x)b(y)|^{1/2}\,|b(y)c(x+y)|^{1/2}\,|c(x+y)a(x)|^{1/2},
\]
using pairwise independence of $x,y,x+y$.

Take $a,b,c$ with $L^2$ norms at most one. For $0\le\Re z\le1$ define $a_z=(a/|a|)|a|^{4z/3}$ where $a\ne0$, and $a_z=0$ elsewhere. Define $b_z,c_z$ similarly. The trilinear mean with these three inputs is bounded and analytic in the open strip and continuous on its closure. On $\Re z=0$ the inputs are one-bounded, so its modulus is at most $\Lambda(g)$. On $\Re z=1$ the inputs have $L^{3/2}$ norms at most one, so \eqref{eq:holder} gives the bound one. At $z=3/4$ we recover $a,b,c$. The three-lines theorem now gives the upper bound $\Lambda(g)^{1/4}$.
\end{proof}

\begin{proof}[Proof of \prop{prop:upper}]
Lemmas~\ref{lem:hilbert} and~\ref{lem:interp} give \eqref{eq:rep-lambda}, since
\[
 \Lambda\left(\bigotimes_i g_i\right)
 \le \Lambda_2\left(\bigotimes_i g_i\right)
 \le\prod_i\Lambda_2(g_i)^{1/2}
 \le\prod_i\Lambda(g_i)^{1/8}.
\]
For the functions $g_i=f\ep(-B_i)$ from \prop{prop:separate} we have $\Lambda(g_i)\le\tau(f)$ for each $i$. Thus $\eta_r^{25}\le D_r^3\tau(f)^{r/8}$. Taking the $25$th root gives \eqref{eq:upper}.
\end{proof}

\clearpage
\appendix
\section{Proof of the tensor inequality}\label{app:tensor}

We prove \thm{thm:nilsson} following Nilsson's argument \cite[Sections~4--6]{Nilsson}. We need only the case of operators on two spaces. We give the proof in terms of vectors on three spaces, choose the matrix weights by a maximal determinant argument, and use permutation symmetry of limiting marginals to estimate the cross terms.

All spaces in this appendix are finite-dimensional complex Euclidean spaces. We use $v^*$ for conjugate transpose and $\|X\|_{\HS}^2=\tr(X^*X)$. A positive matrix means a positive semidefinite matrix. We fix orthonormal bases and use the convention
\[
 \vect(X)=\sum_{a,b}X_{ab}e_a\otimes e_b,\qquad
 \|\vect(X)\|=\|X\|_{\HS}.
\]

\subsection{Reduction to powers of one vector}
For $t\in\sH_1\otimes\sH_2\otimes\sH_3$ let
\[
 \varepsilon(t)=\max_{\|u_1\|=\|u_2\|=\|u_3\|=1}
                |(u_1\otimes u_2\otimes u_3)^*t|,
 \qquad b(t)=\varepsilon(t\otimes\bar t).
\]
We group corresponding factors, so a product vector testing $t\otimes\bar t$ has its $i$th component in $\sH_i\otimes\sH_i$. Writing the components as $\vect(X_i)$ gives
\begin{equation}\label{eq:b}
 b(t)=\max_{\|X_i\|_{\HS}\le1}\abs{t^*(X_1\otimes X_2\otimes X_3)t}.
\end{equation}
Indeed, the inner product in the definition of $\varepsilon$ is the conjugate of the scalar in \eqref{eq:b}. We can take the maximizing $X_i$ to be positive. For $X=\bigotimes_i X_i$, the polar decomposition and Cauchy--Schwarz give
\[
 |t^*Xt|^2\le (t^*|X|t)(t^*|X^*|t).
\]
Both $|X|$ and $|X^*|$ factor across the three spaces, and the respective factors have the same Hilbert--Schmidt norms as the $X_i$.

The main assertion we need is the following special case of Nilsson's multiplicativity theorem.
\begin{proposition}\label{prop:equal}
For every three-fold tensor $t$ and every positive integer $n$,
\begin{equation}\label{eq:b-power}
 b(t^{\otimes n})=b(t)^n .
\end{equation}
\end{proposition}

We first explain why powers of a single vector suffice to handle the distinct operators in \eqref{eq:nilsson}.

\begin{lemma}\label{lem:schmidt}
For $u\in\bigotimes_{i=1}^3\sH_i$ and $v\in\bigotimes_{i=1}^3\sK_i$,
\[
 \varepsilon(u\otimes v)^2\le b(u)b(v).
\]
\end{lemma}

\begin{proof}
A unit test vector in $\sH_i\otimes\sK_i$ has a Schmidt decomposition
$z_i=\sum_j s_{ij} e_{ij}\otimes f_{ij}$, where the two families are orthonormal and $s_{ij}\ge0$, $\sum_j s_{ij}^2=1$. For a triple $\mathbf j=(j_1,j_2,j_3)$ write $s_{\mathbf j}=\prod_i s_{i j_i}$, $e_{\mathbf j}=\bigotimes_i e_{i j_i}$ and similarly $f_{\mathbf j}$. The square of the test value is
\[
 \abs{\sum_{\mathbf j}s_{\mathbf j}(e_{\mathbf j}^*u)(f_{\mathbf j}^*v)}^2
 \le\left(\sum_{\mathbf j}s_{\mathbf j}|e_{\mathbf j}^*u|^2\right)
     \left(\sum_{\mathbf j}s_{\mathbf j}|f_{\mathbf j}^*v|^2\right).
\]
The first sum tests $u\otimes\bar u$ against the product of the three unit vectors $\sum_j s_{ij} e_{ij}\otimes\overline{e_{ij}}$, so it is at most $b(u)$. The second is at most $b(v)$ by the same argument.
\end{proof}

\begin{proof}[Proof of \thm{thm:nilsson} assuming \prop{prop:equal}]
Use \lem{lem:schmidt} with $u=t\otimes\bar t$ and $v=w\otimes\bar w$. Permuting factors within each space does not affect $\varepsilon$. Thus $\varepsilon(u\otimes v)=b(t\otimes w)$ and $b(u)=b(t^{\otimes2})=b(t)^2$ by \prop{prop:equal}. The same calculation for $v$ gives $b(t\otimes w)\le b(t)b(w)$. The reverse inequality follows by taking product tests.

For a positive operator $P$ on two spaces, write $P=\sum_j\lambda_j v_jv_j^*$ in an orthonormal eigenbasis and set $t=\sum_j\sqrt{\lambda_j}v_j\otimes e_j$, introducing a third space. For any unit product vector $u$ on the first two spaces,
\[
 \max_{\|z\|=1}|(u\otimes z)^*t|^2
 =\sum_j\lambda_j|u^*v_j|^2=u^*Pu.
\]
It follows that $\varepsilon(t)^2=h(P)$. Using $t\otimes\bar t$ for $P\otimes\overline P$ also gives $b(t)^2=h(P\otimes\overline P)$. The construction respects tensor products. In particular $g(P)=h(P\otimes\overline P)^{1/2}$ is multiplicative, and $h(P)\le g(P)$ by product tests.

If $0\le P\le I$, then $P\otimes\overline P\le P\otimes I$. To see that $h(P\otimes I)\le h(P)$, expand the two unit test vectors in bases of the extra spaces as $\sum_j u_j\otimes e_j$ and $\sum_k w_k\otimes f_k$. Their value on $P\otimes I$ is
\[
 \sum_{j,k}(u_j\otimes w_k)^*P(u_j\otimes w_k)
 \le h(P)\sum_{j,k}\|u_j\|^2\|w_k\|^2=h(P).
\]
Hence $g(P)\le h(P)^{1/2}$. Multiplying these estimates proves \eqref{eq:nilsson}.
\end{proof}

\subsection{The estimate to be proved}
Fix $t\ne0$, put $d_i=\dim\sH_i$, and set $a_n=b(t^{\otimes n})$ for $n\ge1$, with $a_0=1$. These numbers are positive by taking scalar multiples of the identity in \eqref{eq:b}. For a block of $k$ copies define
\[
 C(d,k)=\binom{k+d^2-1}{d^2-1},\qquad C_i=C(d_i,k).
\]
We will show that for every fixed $k\ge1$,
\begin{equation}\label{eq:ratio}
 \limsup_{n\to\infty}\frac{a_n}{a_{n-k}}
 \le b(t)^k\prod_{i=1}^3 C_i^2 .
\end{equation}

The reason to work with the ratio is that $a_n$ may decay exponentially. An additive approximation to $a_n$ could lose all the information in the estimate. Instead, we shall remove a block of $k$ copies in many different ways and average the resulting operators. Every term in the square of this average will contain a test on the remaining $n-k$ copies. Its value will be bounded by $a_{n-k}$ times a quantity we can estimate independently of $n$.

\subsection{Selecting coordinates}
We need to keep track of subsets of the tensor factors of a matrix. A \emph{density matrix} is a positive matrix of trace one. If $\rho$ is such a matrix on $\sH\otimes\sK$, its marginal on $\sH$ is the matrix $\rho_{\sH}$ determined by
\[
 \tr(\rho_{\sH} A)=\tr\big(\rho(A\otimes I_{\sK})\big).
\]
In coordinates $(\rho_{\sH})_{a,a'}=\sum_b\rho_{ab,a'b}$. Taking this marginal, also called tracing out $\sK$, preserves positivity and trace. We use the same terminology for a subset of the factors of a tensor power, retaining their original order.

In \eqref{eq:b} the matrices optimizing $a_n$ need have no permutation symmetry. We shall find a common set of coordinates on which their relevant marginals become symmetric in the limit.

\begin{lemma}\label{lem:select}
Fix finitely many spaces $\sK_i$ and a positive integer $q$. For each $n$ in a sequence tending to infinity, let $\rho_i^{(n)}$ be a density matrix on $\sK_i^{\otimes n}$. Along a subsequence one can choose sets of $q$ coordinates, the same for all $i$, such that the marginals on those coordinates converge for every $i$ and every limit is invariant under permutations of the $q$ factors.
\end{lemma}

\begin{proof}
For each $m\ge q$ and each $j\le m$, color the $j$-element subsets of $[n]$ by the tuple of their marginals for all $i$, rounded to within $1/m$ in trace norm. More precisely, for each $i,j$ partition the compact set of density matrices into finitely many cells of diameter at most $1/m$ and record their cell indices. The number of colors is independent of $n$. Applying the finite Ramsey theorem successively for $j=1,\ldots,m$ gives, for sufficiently large $n$, a set of $m$ coordinates homogeneous for every $j$.

Take such sets along a sequence with $m\to\infty$. By compactness and diagonal extraction, the marginals on the first $j$ selected coordinates converge for each fixed $j$ and all $i$. Homogeneity gives the same limits on any increasing $j$-tuple of selected coordinates. Fix one family and denote these limits by $\rho_j$. Taking the marginal of $\rho_\ell$ on any $j$ coordinates in increasing order gives $\rho_j$ for $\ell\ge j$.

There is one point to check. The preceding assertion preserves order, whereas we need arbitrary permutations. Let $A_1,\ldots,A_j$ be Hermitian matrices on the single space. Split $(j+1)s$ coordinates into $j+1$ successive blocks of size $s$. For a block $D$ write
\[
 B_D(A)=s^{-1}\sum_{h\in D} A^{(h)},
\]
where $A^{(h)}$ acts as $A$ in coordinate $h$ and as the identity elsewhere. Put the matrices $A_1,\ldots,A_j$ on the first $j$ blocks in order, leaving one block free. Expanding the product of their block averages and using consistency, its expectation in $\rho_{(j+1)s}$ equals $\tr(\rho_j(A_1\otimes\cdots\otimes A_j))$.

Moving a matrix $A$ from its block $D$ to the free block $D'$ changes this expectation by $O(s^{-1/2})$. Indeed, expanding the square gives
\begin{align*}
 &\tr\big(\rho_{(j+1)s}(B_D(A)-B_{D'}(A))^2\big)\\
 &\hspace{35mm}=\frac2s\big(\tr(\rho_1 A^2)-\tr(\rho_2(A\otimes A))\big).
\end{align*}
All pairs of distinct coordinates give the same expectation here since both carry $A$. Apply Cauchy--Schwarz for the positive form $\tr(\rho_{(j+1)s}X^*Y)$, bounding the other block averages by their operator norms.

Using the free block, finitely many moves realize any permutation of the first $j$ matrices. Letting $s\to\infty$ proves that all the permuted product moments agree. Tensor products of Hermitian matrices span the Hermitian matrices on the full space over the reals. Thus $\rho_j$ is permutation invariant. Taking $j=q$ proves the lemma.
\end{proof}

\subsection{Weights for a block}
The next lemma provides the matrix used in the weighted Cauchy--Schwarz inequality below. We need its inverse to give a good estimate against symmetric marginals.

\begin{lemma}\label{lem:weight}
Let $\sH$ have dimension $d$ and fix $k\ge1$. There is a positive definite matrix $R$ on $\sH^{\otimes k}$ with the following properties.
\begin{enumerate}
\item $R$ is a sum of at most $C(d,k)$ matrices $A^{\otimes k}$ with $A\ge0$ and $\|A\|_{\HS}=1$.
\item Writing $J=R^{-1}$, for any two density matrices $\sigma,\gamma$ on $\sH$ and $Q=\sigma^{\otimes k}$, $Q'=\gamma^{\otimes k}$, one has
\[
  \tr(JQJQ')\le1 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Among the candidates $A^{\otimes k}$ in the first assertion, choose a basis for their real span with maximum absolute determinant in fixed coordinates on the span. Such a basis exists by compactness. Its size is at most $C(d,k)$, the dimension of the $k$th symmetric power of the $d^2$-dimensional real space of Hermitian matrices.

Let $R$ be the sum of the basis elements. Every candidate has all its coefficients in this basis of modulus at most one, as may be seen by replacing one column of the determinant. Since the coefficients are real and the basis elements are positive, $R\ge A^{\otimes k}$ for every candidate. Taking $A=I/\sqrt d$ proves positive definiteness.

In particular $R\ge Q^{1/2}$ by taking $A=\sqrt{\sigma}$. Thus $\|R^{-1/2}Q^{1/4}\|_{\op}\le1$, which implies $Q^{1/4}JQ^{1/4}\le I$. Multiplying on both sides by $Q^{1/4}$ gives $0\le Q^{1/2}JQ^{1/2}\le Q^{1/2}$. Consequently
\[
 \tr(JQJQ)=\tr((Q^{1/2}JQ^{1/2})^2)\le\tr Q=1 .
\]
Here we used $\tr(A^2)\le\tr(B^2)$ for $0\le A\le B$, which follows from $\tr((B-A)(B+A))\ge0$. The same bound holds for $Q'$. Apply Hilbert--Schmidt Cauchy--Schwarz to $J^{1/2}QJ^{1/2}$ and $J^{1/2}Q'J^{1/2}$.
\end{proof}

\begin{lemma}\label{lem:sym-marginal}
Let $\rho$ be a density matrix on $\sH^{\otimes k}\otimes\sH^{\otimes k}$ invariant under separate permutations of the two blocks. For the matrix $J$ from \lem{lem:weight} we have
\[
 \vect(J)^*\rho\,\vect(J)\le C(d,k)^2 .
\]
\end{lemma}

\begin{proof}
We first record a formula for the projection $\Pi_{\rm sym}$ onto the symmetric tensors in $(\C^D)^{\otimes k}$. For a uniform unit vector $v\in\C^D$,
\begin{equation}\label{eq:sphere}
 \Pi_{\rm sym}=\binom{k+D-1}{D-1}\E_v(vv^*)^{\otimes k}.
\end{equation}
For a quick verification let $z$ have independent standard complex Gaussian coordinates, normalized by $\E|z_j|^2=1$. The entries of $\E(zz^*)^{\otimes k}$ are the numbers of permutations matching the row indices to the column indices. This follows from independence and $\E z_j^a\overline{z_j}^{\,b}=\one_{a=b}\,a!$. Hence the expectation is $k!\Pi_{\rm sym}$. The direction $z/\|z\|$ is uniform and independent of the radius, so $\E_v(vv^*)^{\otimes k}$ is proportional to the projection. Taking traces gives \eqref{eq:sphere}.

Consider the unit vector $w=\vect(\sqrt{\rho})$ on the two blocks and a copy of each. The marginal of $ww^*$ on the original blocks is $\rho$. Pair each factor with its copy. A permutation $U$ on either block commutes with $\sqrt\rho$ and is real, so
\[
 (U\otimes U)w=\vect(U\sqrt\rho\,U^{\mathsf T})=w,
\]
where $U$ acts trivially on the other block. Thus $w$ is symmetric in the $k$ pairs of each block separately. Its rank-one matrix $ww^*$ is bounded above by the tensor product of the two symmetric projections, each with $D=d^2$.

Use \eqref{eq:sphere} on both projections and trace out the copies. Each unit vector on $\sH\otimes\sH$ gives a density matrix on its first factor. We conclude that
\[
 \rho\ \le\ C(d,k)^2\,\E_{\sigma,\gamma}
                 \big(\sigma^{\otimes k}\otimes\gamma^{\otimes k}\big)
\]
for a probability distribution on pairs of density matrices. In the chosen bases,
\[
 \vect(J)^*(A\otimes B)\vect(J)=\tr(J^* A J B^{\mathsf T}).
\]
Since $J$ is Hermitian and $\gamma^{\mathsf T}$ is a density matrix, \lem{lem:weight} bounds the contribution of every pair by one. This proves the claim.
\end{proof}

\subsection{Averaging the insertions}
We now prove \eqref{eq:ratio}. Keep $k$ fixed and take an integer $L\ge2$. For each $n$ choose maximizing positive matrices $X_i$ in \eqref{eq:b} for $t^{\otimes n}$, with $\|X_i\|_{\HS}=1$, and put $X=\bigotimes_i X_i$. Thus
\[
 a_n=\|X^{1/2}t^{\otimes n}\|^2.
\]
We suppress the dependence of the $X_i$ on $n$. Regard $\vect(X_i)$ as a unit vector on $n$ copies of $\sH_i\otimes\sH_i$, pairing the row and column at each coordinate.

Start with a sequence tending to infinity along which $a_n/a_{n-k}$ tends to its upper limit, possibly infinite. Apply \lem{lem:select} to the three matrices $\vect(X_i)\vect(X_i)^*$ with $q=kL$. Pass to the resulting subsequence and divide the selected coordinates, in order, into $L$ disjoint blocks of size $k$. Call this family $\mathcal B$. For each $i$ use \lem{lem:weight} in dimension $d_i$ to choose $R_i,J_i$, independent of $n,L$, and let $R=\bigotimes_i R_i$, $J=R^{-1}$.

Write $t_j=t^{\otimes j}$. For $S\in\mathcal B$ define the linear map
\[
 V_S z=X^{1/2}\big(z_S\otimes(t_{n-k})_{S^c}\big),
 \qquad V=\frac1L\sum_{S\in\mathcal B}V_S.
\]
The expression in parentheses places $z$ at the coordinates of $S$ in order and a copy of $t$ at each other coordinate. All the vectors $V_S t_k$ coincide. We can therefore average the maps before estimating their norms. We have
\begin{align}
 a_n=\|Vt_k\|^2
 &\le \|VJ^{1/2}\|_{\HS}^2\|R^{1/2}t_k\|^2 \notag\\
 &\le (t_k^*Rt_k)\,\frac1{L^2}
       \sum_{S,S'\in\mathcal B}\abs{\tr(JV_S^*V_{S'})}. \label{eq:insertion}
\end{align}
By the first assertion of \lem{lem:weight}, expanding $R$ gives at most $\prod_i C_i$ terms, each bounded in the quadratic form by $b(t)^k$. Therefore
\begin{equation}\label{eq:cost}
 t_k^*Rt_k\le b(t)^k\prod_i C_i .
\end{equation}

\begin{lemma}\label{lem:cross}
For the blocks and maps above, the diagonal terms satisfy
\[
  \abs{\tr(JV_S^*V_S)}\le a_{n-k}\prod_i\|J_i\|_{\HS}.
\]
For distinct $S,S'$ the corresponding estimate along the chosen subsequence is
\[
  \abs{\tr(JV_S^*V_{S'})}\le a_{n-k}\left(\prod_i C_i+o(1)\right).
\]
The error tends to zero with $n$ for fixed $k,L$.
\end{lemma}

\begin{proof}
First suppose $S\ne S'$. Write $a,b,u$ for row indices on $S,S'$ and their common complement, and $a',b',u'$ for column indices. Each index includes all three spaces. Expanding the two insertions in the trace gives
\[
 \tr(JV_S^*V_{S'})
 =\sum_{a,b,u,a',b',u'}J_{b'a}\,
 \overline{(t_k)_b(t_{n-2k})_u}\,
 X_{abu,a'b'u'}\,(t_k)_{a'}(t_{n-2k})_{u'} .
\]
In this formula $t_0$ denotes the scalar $1$. Contract the row index of $S$ with the column index of $S'$ by setting
\begin{equation}\label{eq:contraction}
 Z_{bu,a'u'}=\sum_{a,b'}J_{b'a}X_{abu,a'b'u'} .
\end{equation}
The remaining row block $S'$ and column block $S$ are identified in order. Because $J$ and $X$ factor across the three spaces, so does $Z=\bigotimes_i Z_i$. In particular,
\begin{equation}\label{eq:residual}
 \abs{\tr(JV_S^*V_{S'})}
 =|t_{n-k}^*Zt_{n-k}|\le a_{n-k}\prod_i\|Z_i\|_{\HS}
\end{equation}
by the unrestricted matrix maximum in \eqref{eq:b}.

For each $i$ let $\rho_i$ be the marginal of $\vect(X_i)\vect(X_i)^*$ on the row coordinates of $S$ and the column coordinates of $S'$. Formula \eqref{eq:contraction} gives
\[
 \|Z_i\|_{\HS}^2=\vect(J_i)^*\rho_i\,\vect(J_i).
\]
Indeed, $J_{i,b'a}=\overline{J_{i,ab'}}$, so the contraction takes the inner product against $\vect(J_i)$ on the retained indices. Summing the squared moduli over the remaining indices gives exactly this marginal.

By the choice of coordinates, $\rho_i$ converges to a density matrix invariant under separate permutations of the two blocks. To check this, permute the paired coordinates inside $S$ and inside $S'$ independently in the limiting marginal on all $kL$ coordinates. Tracing out the unused factors leaves the prescribed permutations on the retained rows and columns. Disjointness of $S,S'$ is essential here. By \lem{lem:sym-marginal} the limiting quadratic form is at most $C_i^2$. Substitution in \eqref{eq:residual} gives the second assertion.

If $S=S'$, the same expansion instead gives the contraction
\[
 Z_{u,u'}=\sum_{a,a'}J_{a'a} X_{au,a'u'} .
\]
It still factors across the spaces. Applying Cauchy--Schwarz to the sum for each entry of $Z_i$ and then summing in the remaining indices gives
$\|Z_i\|_{\HS}\le\|J_i\|_{\HS}\|X_i\|_{\HS}=\|J_i\|_{\HS}$. Use \eqref{eq:residual} with this contraction to obtain the diagonal bound.
\end{proof}

\begin{proof}[Proof of \prop{prop:equal}]
The case $t=0$ is immediate. Otherwise combine \eqref{eq:insertion}, \eqref{eq:cost} and \lem{lem:cross}. Of the $L^2$ terms, just $L$ are diagonal. Our subsequence realizes the upper limit, so
\[
 \limsup_{n\to\infty}\frac{a_n}{a_{n-k}}
 \le b(t)^k\left(\prod_i C_i\right)
 \left(\frac1L\prod_i\|J_i\|_{\HS}
        +\left(1-\frac1L\right)\prod_i C_i\right).
\]
Let $L\to\infty$ with $k$ fixed. The $J_i$ are fixed in this limit, which proves \eqref{eq:ratio}.

Let $B_k=b(t)^k\prod_i C_i^2$. For every $\epsilon>0$ the inequality $a_n\le(B_k+\epsilon)a_{n-k}$ holds for all sufficiently large $n$. Iterating in each residue class modulo $k$ and then letting $\epsilon$ decrease to zero gives
\[
 \limsup_{n\to\infty}a_n^{1/n}\le B_k^{1/k}
       =b(t)\left(\prod_i C(d_i,k)\right)^{2/k}.
\]
Since the $d_i$ are fixed, each $C(d_i,k)$ is polynomial in $k$. Letting $k\to\infty$ bounds the upper limit by $b(t)$. Finally, product tests give $a_{jn}\ge a_n^j$ for every $j,n$. Thus $a_n^{1/n}\le b(t)$ for each $n$, while $a_n\ge b(t)^n$ by the same product construction. This proves \eqref{eq:b-power} and completes the proof of \thm{thm:nilsson}.
\end{proof}

\end{document}